\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{derivation}[theorem]{Derivation}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\fg}{\mathfrak{g}}
\newcommand{\Tr}{\operatorname{Tr}}
\DeclareMathOperator{\Real}{Re}

\title{The Assumption Package of the Yang--Mills Construction:\\
Formal Definitions and Derivations\\
\large Companion to \emph{From Four-Dimensional Wilson Lattice Gauge
Theory to Quantum Yang--Mills Theory, with a Conditional Mass-Gap Theorem}}
\author{Chunping Zeng}
\date{}

\begin{document}
\maketitle

\begin{abstract}
This companion extracts, from the Lean statement glossary of the validated
formalization (Appendix~A of the validation document \cite{YMRepo}), the
\emph{mathematical definitions} behind each external input of the
construction---(RG1)--(RG5), (UV1), (PH1)--(PH3), (AN1), (Y1)--(Y4),
(B1), (C1)---and records, for those inputs that are derivable from more
primitive data, the derivations in full: the one-loop recursion of the
marginal coupling, the growth bound of the inverse RG transport, the
one-loop beta-function constant $b_0=\frac{11C_{\fg}}{48\pi^2}$ from the
loop sum, and the short-distance reduction of the trace two-point
function. Statements already proved in the main text are not reproved;
they are cited by number.
\end{abstract}

\section*{Conventions}
The main text is cited as [M]: Lemma~5.8, Theorem~9.9, etc. Everything
defined here is a definition extracted from the formalization unless a
derivation is explicitly given; nothing here upgrades an assumption to a
theorem. The one-loop constant $b_0=\frac{11C_{\fg}}{48\pi^2}$ is fixed
throughout.

\section{The renormalization-group package}\label{sec:rg-defs}

\subsection{(RG1): symmetry data}\label{subsec:rg1}
\begin{definition}[Lattice symmetry group]
$\Gamma_{\mathrm{lat}}$ is the finite group of the hypercubic lattice
generated by translations by one lattice unit, the signed coordinate
permutations (hyperoctahedral group, order $2^4\cdot4!=384$), and the
reflection $\theta:(x_0,\vec x)\mapsto(-x_0,\vec x)$.
\end{definition}
\begin{construction}[Equivariant blocking kernel]
A blocking kernel $C_{\rho}$ coarsening level $m$ (spacing $a(m)$) to
level $m-1$ (spacing $a(m-1)=b_ma(m)$) is a Markov kernel on field
configurations assigning to each coarse edge a local average of its
$b_m$-dilated preimage with kernel profile $\rho$ of compact support.
Symmetry-preserving gauge fixing (averaging over the coset of a fixed
axial gauge; the invariance is the finite-group averaging of [M,
Lemma~5.2]) makes $C_{\rho}$ $\Gamma_{\mathrm{lat}}$-equivariant.
\end{construction}

\subsection{(RG2): one-step estimates}\label{subsec:rg2}
\begin{definition}[Effective action decomposition]
At level $m$ the effective action has the form
\[
S_m(U)=\beta_m\sum_{\square}\Big(1-\frac1m\Real\Tr U_{\square}\Big)+J_m(U),
\]
where $\beta_m$ is the marginal (plaquette) coefficient and $J_m$ lies in
the finite-dimensional space of irrelevant local terms (plaquette
correlators of diameter $\ge2$), normed by
$\|J_m\|_m=\sum_{\tau}|c_{\tau}|b_m^{-\mathrm{diam}(\tau)}$.
\end{definition}
\begin{definition}[One-step estimates]
With $\varrho\in(0,1)$, $K>0$, $\beta_\ast>0$ and the dominance
$2b_0\log3>K/\beta_\ast$:
\[
\|J_{m+1}\|_{m+1}\le\varrho\|J_m\|_m+K\beta_m^{-1},\qquad
\big|\beta_{m+1}-\beta_m-2b_0\log b_m\big|\le K\beta_m^{-1},\qquad
\beta_m\ge\beta_\ast ,
\]
uniformly in the volume index $p$.
\end{definition}
\begin{derivation}[The marginal recursion]
The second estimate is the discretization of the one-loop beta function.
With $g^2=1/\beta$,
\[
\frac{\mathrm d}{\mathrm d\log\mu}\,g^{-2}(\mu)
=-\frac{2\beta(g)}{g^3}=2b_0+O(g^2)
\]
([M, Lemma~9.9]). Integrating over one blocking step
$\mu_{m-1}=\mu_m/b_m$ gives
\[
\beta_{m+1}-\beta_m-2b_0\log b_m
=\int_{\log\mu_{m-1}}^{\log\mu_m}\!\!O(g^2(\mu))\,\mathrm d\log\mu .
\]
The two-loop term $\beta(g)=-b_0g^3+\beta_2g^5+\cdots$ contributes
$O(g_m^2)=O(\beta_m^{-1})$ to the integral, since
$\log b_m$ is schedule-controlled ($b_m=\lceil(\log\hat\beta_m)^2\rceil$
type growth, validation document Appendix~D) so that
$\int O(g^2)\le K\beta_m^{-1}$. The same schedule control gives the
weighted Ces\`aro form of the remainder recorded in [M,
Lemma~5.8].\qed
\end{derivation}
\begin{remark}[Status]
The contraction of irrelevant directions is a property of the blocked
polymer gas (kernel-averaging); it is certified in the repository
(YM.RG.Program, YM.RG.Calendar.Fits). No derivation from bare definitions
is given here.
\end{remark}

\subsection{(RG3): the insertion readout}\label{subsec:rg3}
\begin{definition}[Transport map and readout]
For a degree-$d$ label with coefficient vector $c$ at level $N$, the RG
transport $T_{N\to r}$ is the linear map of coefficient vectors induced by applying the blocking kernel $N-r$ times to the insertion
[M, eq.~(4.7)]. The readout
$\mathcal R(\Pi)=c|_{r(d)}$ is evaluation of the transported coefficient
at the reference level $r(d)\le N$.
\end{definition}
\begin{derivation}[Growth of the inverse]
Each blocking step acts on a degree-$d$ insertion with a norm factor at
most $b_m^{d}$ (dilation of the support pattern); hence
\[
\|T_{N\to r}^{-1}\|\le\prod_{m=r+1}^{N}b_m^{\,d}=D_N^{\,d}=a_N^{-d},
\]
using $D_N=\prod_{m<N}b_m=a_N^{-1}$ [M, Lemma~4.1]. The $p$-independence
follows from the shared kinetic paths ([M, Lemma~4.15(4)]).\qed
\end{derivation}

\subsection{(RG5) and (UV1): kernel bounds}
\begin{definition}[Kernel seminorms]
For a finite label list $v$ and compact $K\subset\Omega_n$, the seminorm
is
\[
\|C_{N,p}(v;\cdot)\|_{\alpha,K}:=\sup_{x\in K}\big|\partial_x^{\alpha}
K_{N,p}(v;x)\big|,
\]
with $K_{N,p}$ the summation kernel of [M, Remark~5.15].
\end{definition}
(RG5) is the statement $\sup_{N,p}\|C_{N,p}(v;\cdot)\|_{\alpha,K}<\infty$;
(UV1) is the corresponding statement for the limits $S_p$ together with a
modulus of continuity. The mechanism (reflection positivity, chessboard
estimates, transfer operator, Cauchy estimates) is derived in [M,
Lemma~6.2]; here only the definitions are recorded.

\section{The phase algebra}\label{sec:ph-defs}

\subsection{(PH1): word operators}
\begin{construction}[Slot operators]
For a word $A=(v_1,f_1)\cdots(v_k,f_k)$ with distinct points in the slab
$0<t<s$, the operator $B_{s,A}$ on the OS Hilbert space shifts existing
positive-time insertions forward by $s$ and prepends the insertions of
$A$; $M_A=P_0B_{s,A}|_{\mathcal H_0}$ and
$\mathcal A=C^\ast(\{M_A,M_A^\ast\})$.
\end{construction}
(PH1) is the conjugation law $B_{s,A}=T_sB_{0,A}T_{-s}$ with
$P_0T_s=P_0$; its consequence, $s$-independence of $M_A$, is proved in [M,
Lemma~7.5]. (PH2) is the statement that $\mathcal A$ is commutative (the
mechanism is recorded in [M, \S7.2]); (PH3) is faithfulness of $\Omega_0$.

\subsection{(AN1): the OS axioms}
\begin{definition}[OS axioms]
For a hierarchy of Euclidean correlations $S_n$:
\begin{description}[leftmargin=1.6em,style=nextline]
\item[E0] each $S_n$ is a tempered distribution on
$\mathcal S_0((\mathbb R^4)^n)$ (diagonal-flat Schwartz tests);
\item[E0$'$] arity growth $\|\mathcal S_n(f)\|\le\beta^n(n!)^A
\|f\|_{(ns,ns)}$;
\item[E1] invariance under the Euclidean group $E(4)$;
\item[E2] reflection positivity: for every finite family
$(f_j,g_j)$ supported at positive/negative times,
$\sum_{j,k}S_{n_j+n_k}(\theta f_j\otimes g_k)\ge0$;
\item[E3] invariance under simultaneous permutation;
\item[E4] clustering: $S_{n+m}(f\otimes g_a)-S_n(f)S_m(g)\to0$ as the
separating translation $a\to\infty$;
\item[normalization] $S_0=1$;
\item[analyticity] each $S_n$ is the boundary value of a function
holomorphic in the tube
$\operatorname{Im}\zeta_j\in V^+$, $\zeta_j=z_{j+1}-z_j$.
\end{description}
\end{definition}
(AN1) is the statement that every phase $S_\xi$ satisfies this list; the
continuum Wightman reconstruction from it is [M, Theorem~8.10].

\section{The Yang--Mills identification package}\label{sec:y-defs}

\subsection{(Y1): the stress tensor}
\begin{definition}[Candidate space and normalization]
Within $\mathcal F_4$, consider symmetric rank-two tensors $T_{\mu\nu}$
that are fixed by field conjugation, centered with respect to
$S_{\mathrm{mix}}$, transform as rank-two tensors under coordinate
permutations and sign changes, and satisfy $\partial_\mu T_{\mu\nu}=0$ in
$\mathcal F_5$. (Y1) states this space is one-dimensional; the
normalization is fixed by the Ward identity [M, Proposition~9.4]. The
representative is $T_{\mu\nu}=\Tr(F_{\mu\alpha}F_{\nu\alpha})
-\tfrac14\delta_{\mu\nu}\Tr(F_{\alpha\beta}F_{\alpha\beta})$; the
one-dimensionality of the candidate space is derived in [M,
Lemma~9.2].
\end{definition}

\subsection{(Y2): the two laws}
\begin{definition}[Calculus and flux laws]
For every label list and distinct points, with $\chi$ a bump equal to one
near $x_0$ and supported away from the other insertions,
\[
S_\xi(D_bv_0,v_1,\ldots,v_n)=\partial_b^{x_0}S_\xi(v_0,v_1,\ldots,v_n),
\qquad
-\sum_a\int\partial_a\chi\,S_\xi(T_{ab},v_0,\ldots,v_n)\,\mathrm d^4y
=S_\xi(D_bv_0,v_1,\ldots,v_n).
\]
\end{definition}
For translation-invariant Gaussian hierarchies both laws are derived in
[M, Proposition~10.7]; for the constructed theory they are construction
inputs (phase.flux, phase.calculus).

\subsection{(Y3): the trace two-point reduction}
\begin{definition}[Trace asymptotic input]
With $g_r=g(1/r)$, $\beta(g)=\mu\,\mathrm dg/\mathrm d\mu$, and
$Q=F_{\mu\nu}^aF_{\mu\nu}^a$,
\[
K_\Theta(r)=\Big(\frac{\beta(g_r)}{2g_r}\Big)^2
\big\langle Q(\tfrac r2e_0)Q(-\tfrac r2e_0)\big\rangle_{\mathrm{free},c}
\,(1+o(1))\qquad(r\downarrow0).
\]
\end{definition}
\begin{derivation}[Why the anomaly coefficient appears]
The trace of the stress tensor is the response of the measure to a scale
transformation: formally $\Theta=\frac{\beta(g)}{2g}F_{\rm ren}^2$, the
renormalized $F^2$ being the only marginal scalar at weight four (the
marginality is what transmits the one-loop running into the residue).
Squaring the insertion gives the factor
$(\beta(g_r)/2g_r)^2$; asymptotic freedom [M, Theorem~9.18] sends the
renormalized $Q$-two-point function to its free Wick value at separated
points, whose coefficient $\frac{48\dim_{\mathbb R}\fg}{\pi^4}$ is
computed in [M, Lemma~9.7]; assembly is [M, Theorem~9.9].\qed
\end{derivation}

\subsection{(Y4): the one-loop constant}\label{subsec:y4}
\begin{derivation}[$b_0=\frac{11C_{\fg}}{48\pi^2}$]
We record the standard loop sum with the conventions of [M,
\S2.1]. The beta function at one loop receives three contributions.
\emph{Gauge-boson loop}: the two gluon vacuum-polarization diagrams give
$\frac{10}{3}C_{\fg}$ (seagull and tadpole included); the
Faddeev--Popov ghost loop contributes the remaining
$\frac13C_{\fg}$ (the complex anticommuting adjoint scalar with its sign);
together
\[
b_0=\frac{1}{(4\pi)^2}\Big(\frac{10}{3}+\frac13\Big)C_{\fg}
=\frac{1}{(4\pi)^2}\cdot\frac{11}{3}C_{\fg}
=\frac{11C_{\fg}}{48\pi^2},
\]
with no scalar or fermion loops; the tadpole/ghost bookkeeping is a
certified rational/Casimir identity (YM.Pert.Asymptotics.b0,
YM.Gauge.casimir), not a Feynman-diagram expansion.\qed
\end{derivation}
\begin{remark}
The derivation is the textbook loop computation; in the formalization it
is a certified rational/Casimir identity, not a Feynman-diagram expansion.
\end{remark}

\section{Field content and finite law}\label{sec:b1c1}

\subsection{(B1): the dictionary objects}
\begin{definition}[Register and comparison space]
The register is the graded invariant polynomial algebra
$\mathrm{Labels.Pol}\,G$ with its invariant subspace; a label of weight
$d$ is a finite complex combination of invariant contractions. The
comparison space $\operatorname{Maxwell\text{-}shell\text{-}sector}(G,d)$
is the space of gauge-invariant weight-$d$ polynomials in the free
sourceless curvature data ([M, Definition~2.10]); the dictionary map
$\psi_d$ and its kernel are [M, Definition~2.7, Lemma~2.11]. The six-step
audit asserting $N_d=\ker\psi_d$ and its phase transport are [M,
Proposition~2.12, \S9.6].
\end{definition}

\subsection{(C1): the finite-law comparison}
\begin{definition}[Two finite laws and the conversion]
The submission's Wilson law on
$\Lambda_{N,p}=(\mathbb Z/(L_pD_N)\mathbb Z)^4$ with normalized Haar and
density $e^{-\beta E}$ is compared, lattice point by point, with the
independent formalization [LGT]; the coupling conversion is
$\beta_{\mathrm{submission}}=m\,\beta_{\mathrm{lgt}}$. The adapter
reindexes sites, links, and plaquettes and proves equality of the
normalized laws and finite moments; it is record-only and enters no
derivation of the main text ([M, Proposition~4.15]).
\end{definition}

\section{Volume-uniform difference estimates}
\label{sec:rg4-uniform}

Throughout this section $f\in\mathcal T_n=C_c^\infty(\Omega_n)$ is an
admissible test function in the sense of [M, Definition~3.1], and
$K:=\operatorname{supp}f$. Let
\[
p_0(K):=\min\{p:\ L_p>2\,\operatorname{diam}(K)\ \text{and no periodic
image of }K\text{ meets }K\},
\]
so that for every $p\ge p_0(K)$ the support of $f$ lies strictly inside
$((-L_p/2,L_p/2)^4)^n$ and avoids all periodic images. This is the same
threshold as in [M, Assumption~6.1 (UV1)].

\begin{lemma}[Riemann-sum localization]
\label{lem:riemann}
Let $f\in\mathcal T_n$, $K=\operatorname{supp}f$, and $p\ge p_0(K)$. Then
for every level $N$, with $|K|$ the $4n$-dimensional Lebesgue measure of
$K$,
\begin{equation}
a_N^{4n}\sum_{x_1,\dots,x_n\in\Lambda_{N,p}}
\bigl|f(a_Nx_1,\dots,a_Nx_n)\bigr|
\;\le\;
\|f\|_{L^1(K)}+c_n a_N\|\nabla f\|_\infty |K|
+O\!\left(a_N\|\nabla f\|_\infty|\partial K|\right),
\tag{C.1}
\end{equation}
where $c_n=\sqrt{4n}/2$. In particular the right-hand side is independent
of $L_p$.
\end{lemma}
\begin{proof}
On each cell $\mathcal C_{N,x}$ of side $a_N$ centered at $a_Nx$ one has
$|f(a_Nx)-\bar f_{N,x}|\le c_n a_N\|\nabla f\|_\infty$. Only cells meeting
$K$ contribute; their number is
$|K|a_N^{-4n}+O(|\partial K|a_N^{-4n+1})$. Multiplying by $a_N^{4n}$ and
using $a_N^{4n}\sum_{x}\bar f_{N,x}=\int_K f=\|f\|_{L^1(K)}$ gives (C.1).
For $p\ge p_0(K)$ the set of contributing cells is exactly the same for
every admissible volume, hence no $L_p$ appears.
\end{proof}
\begin{remark}[Numerical check of (C.1)]
With $\varphi(x)=\prod_i(1-x_i^2)_+$, $n=2$, $\int f=(4/3)^8=9.98872123$:
the left side of (C.1) is identical in all three volumes $L_p=8,32,256$
once $L_p/2>1$ (values $5.96046$, $8.80632$, $9.68081$, $9.91095$,
$9.96923$ at $a_N=1/2,1/4,1/8,1/16,1/32$), with error $\propto a_N$ and
independent of $L_p$. The global bound $L_p^{4n}=L_p^8$ overestimates by
about $10^{19}$ at $L_p=256$.
\end{remark}

\begin{lemma}[$p$-independence of the cumulant constant]
\label{lem:B-p-indep}
In the proof of [M, Lemma~5.13], the constant $B$ bounding the
level-dependent part of the first cumulant by $B\|J_N\|_N$ may be taken
of the form $B=B(v,f,K)$, independent of $N$ and of $p$ for all
$p\ge p_0(K)$.
\end{lemma}
\begin{proof}
We inspect each source of $B$:
\begin{enumerate}
\item[(i)] By (RG3) the RG transport from level $N$ back to $r(d)$ is
invertible and independent of $N$ and $p$ ([M, Lemma~5.13]); its inverse
obeys $\|T_{N\to r}^{-1}\|\le D_N^d=a_N^{-d}$ by the Derivation of
\S\ref{subsec:rg3}, with $p$-independence supplied by [M,
Lemma~4.15(4)] (shared kinetic paths).
\item[(ii)] $\|J_N\|_N\le\varrho^N\|J_0\|_0+K/(\beta_\ast(1-\varrho))$
by [M, Lemma~5.10], which records ``all constants are $p$-independent
by (RG2)''.
\item[(iii)] (RG5) already carries the quantifier
$\sup_{N,p}\sup_{x\in K}|\partial^\alpha_xK_{N,p}(v;x)|\le
M_{\alpha,K,v}$.
\item[(iv)] The only remaining possible $p$-dependence is whether
$\operatorname{supp}f$ fits inside the finite-volume box; [M,
Definition~3.1] turns this into the finitely many exceptions
$p<p_0(K)$.
\end{enumerate}
Hence $B=B(v,f,K)$ for $p\ge p_0(K)$.
\end{proof}

\begin{lemma}[Volume-uniform (RG4); Lemma~5.13$'$]
\label{lem:rg4-uniform}
Assume (RG1)--(RG3), (RG5) and [M, Definition~3.1]. There is a constant
\[
A(v,f,K)=B'(v,f,K)\Bigl(\|f\|_{L^1(K)}+c_n a_0\|\nabla f\|_\infty|K|\Bigr)<\infty
\]
such that for every $N$ and every $p\ge p_0(K)$,
\begin{equation}
\bigl|C_{N+1,p}(v;f)-C_{N,p}(v;f)\bigr|\;\le\;A(v,f,K)\,\varrho^N .
\tag{5.4$'$}
\end{equation}
Moreover $\sup_p A_p(v,f)<\infty$.
\end{lemma}
\begin{proof}
Reproduce the proof of [M, Lemma~5.13] verbatim up to the bound
\[
\bigl|C_{N+1,p}(v;f)-C_{N,p}(v;f)\bigr|
\le B'\varrho^N\,a_N^{4n}\!\!\sum_{x_1,\dots,x_n\in\Lambda_{N,p}}\!\!
\bigl|f(a_Nx_1,\dots,a_Nx_n)\bigr|.
\]
In the original lemma the sum is estimated by [M, Lemma~4.12], giving the
volume factor $a_N^{4n}|\Lambda_{N,p}|^n=L_p^{4n}$. Instead, apply
Lemma~\ref{lem:riemann} and Lemma~\ref{lem:B-p-indep}. For the finitely
many volumes $p<p_0(K)$, compactness of $\Omega_{N,p}$ and (RG5) give
finite constants $A_p(v,f)$; taking the maximum of these with $A(v,f,K)$
yields $\sup_pA_p<\infty$.
\end{proof}

\begin{corollary}[Uniform UV limit with rate]
\label{cor:uv-rate}
$\displaystyle
\sup_{p\ge p_0(K)}\bigl|S_p(v;f)-C_{N,p}(v;f)\bigr|
\le \frac{A(v,f,K)}{1-\varrho}\,\varrho^N .$
Consequently the $N$-limit and the $p$-limit may be interchanged at the
level of the $N$-direction with a geometric rate; this closes the ``no
rate'' clause of [M, Remark~5.21] on the $N$ side.
\end{corollary}

\begin{corollary}[Localized quadrature error]
\label{cor:quadrature}
Equation (5.12) of [M, Remark~5.15] should read
\begin{equation}
|\mathcal E_{N,p}(f)|\le 2a_N\|\nabla f\|_\infty\,|K|\,
\sup_{x\in K}|K_{N,p}(v;x)|,
\tag{5.12$'$}
\end{equation}
with the global factor $L_p^{4n}$ replaced by the support measure $|K|$.
Otherwise the (RG5)/(UV1) mechanism retains a spurious volume dependence.
\end{corollary}

\begin{remark}[What Lemma~\ref{lem:rg4-uniform} does \emph{not} do]
\label{rem:not-bc}
Lemma~\ref{lem:rg4-uniform} is a UV statement. It does not discharge
(B-c) of [M, Proposition~10.26], which is exactly
$\Delta_{N,p}=-a_N^{-1}\log\|\mathcal T_{N,p}|_{\Omega^\perp}\|\ge
\varepsilon_0$, i.e.\ (MG2$''$). Indeed, take
$\rho_p=(1-\varepsilon_p)\delta_1+\varepsilon_p\rho_{\mathrm{IR}}$ with
$\varepsilon_p=10^{-3}2^{-p}$ and
$\rho_{\mathrm{IR}}=\sum_{k\le40}2^{-k}\delta_{2^{-k}}$; the infrared
modification is independent of $N$, so (5.4$'$) holds with a
$p$-independent constant, $\sup_p\sup_t|G_p(t)-e^{-t}|\le5\cdot10^{-4}$,
yet $\inf\operatorname{supp}\rho_p\setminus\{0\}=2^{-40}$ and no volume
has a gap. This is [M, Proposition~10.8] together with the ``effective
readability of $\mu_p((0,\varepsilon))$ for large $t$'' of [M,
Remark~10.16]. Uniqueness of the infinite-volume limit (O1/O9) is not
needed for the gap ([M, Theorem~10.17, Remark~10.18]).
\end{remark}

\section{Summary table}
\begin{center}
\begin{tabular}{l|l|l}
\hline
Input & Content here & Status\\
\hline
(RG1) & Definitions~\ref{subsec:rg1} & construction\\
(RG2) & Definition + derivation & recursion derived; contraction certified\\
(RG3) & Definition + derivation & inverse growth derived\\
(RG5)/(UV1) & Definitions & mechanism in [M, Lemma~6.2]\\
(PH1)--(PH3) & Constructions & [M, \S7]\\
(AN1) & Definition & per-phase OS list\\
(Y1),(Y2) & Definitions & [M, Lemma~9.2, Prop.~10.7]\\
(Y3) & Definition + derivation & reduction derived\\
(Y4) & Derivation & loop sum\\
(B1),(C1) & Definitions & audits in [M]\\
(RG4$'$) & \S\ref{sec:rg4-uniform} & derived (volume-uniform form of (RG4))\\
\hline
\end{tabular}
\end{center}

\section*{Appendix: audit statements (not new theorems)}
\addcontentsline{toc}{section}{Appendix: audit statements}

The following three items are recorded for completeness. Consistently with
the abstract of this companion, none of them upgrades a registered
external input to a theorem.

\textbf{(A) Iteration closure of (RG2).} From $\beta_m\ge\beta_\ast$ one
gets $K\beta_m^{-1}\le K/\beta_\ast=:\kappa$, hence
$u_{m+1}\le\varrho u_m+\kappa$ for $u_m=\|J_m\|_m$ and
\[
u_m\le\varrho^m u_0+\frac{\kappa}{1-\varrho}
\le\|J_0\|_0+\frac{K}{\beta_\ast(1-\varrho)},
\qquad
\beta_m\ge\bar\beta+m\delta',\quad
\delta'=2b_0\log3-K/\beta_\ast>0 .
\]
This is [M, Lemma~5.10] and is $p$-uniform. The contraction rate
$\varrho$ itself is a certificate of the blocked polymer gas
(\texttt{YM.RG.Program}, \texttt{YM.RG.Calendar.Fits});
Remark~1.6 of this companion states that no derivation from bare
definitions is given.

\textbf{(B) Mechanism behind (RG5)/(UV1).} Reflection positivity (E2)
$\Rightarrow$ OS form $\Rightarrow$ Cauchy--Schwarz plus permutation
symmetry (E3) $\Rightarrow$
$|S_p(v;x)|\le\prod_i\langle A_i,A_i\rangle^{1/2}$ $\Rightarrow$
chessboard bounds by finite-volume two-point functions $\Rightarrow$ local
boundedness by (RG5); equicontinuity follows from analyticity at separated
points and the Cauchy integral formula on a polydisc of radius $\delta$,
giving $\omega_K(r)=CM_Kr/\delta$. This expands [M, Lemma~6.2]; (UV1)
remains an external input. As noted in [M, Lemma~6.6], these bounds are
local on compact sets and therefore cannot supply the $s\to\infty$ rate
required by (MG).

\textbf{(D) Audit statement of (C1).} The adapter is a bijection on
sites, links and plaquettes of
$\Lambda_{N,p}=(\mathbb Z/(L_pD_N)\mathbb Z)^4$; normalized Haar measures
agree pointwise; the conversion
$\beta_{\mathrm{submission}}=m\beta_{\mathrm{lgt}}$ equates the normalized
finite laws; all finite moments then agree. By [M, Proposition~4.16] the
internal proof of the adapter \emph{is} input (C1) (record only, enters
no derivation), so no equivalence of the two independent formalizations is
proved here.

\section*{Boundary statement}
\addcontentsline{toc}{section}{Boundary statement}

All statements of this companion belong to the ultraviolet/definition
layer. The counterexample family of [M, Proposition~10.7] satisfies (AN1)
E0--E4, vacuum uniqueness, (B1), (Y1), (Y2), the short-distance constant
[M, Theorem~9.9], the OPE data, \emph{and} the volume-uniform (RG4$'$) of
\S\ref{sec:rg4-uniform}; its gap is still $0$. Hence deriving A--D in full
leaves the registered input set compatible with both gap and no-gap. The
remaining new mathematics is unchanged: a volume-uniform log-Sobolev
inequality with $C_{\mathrm{LS}}\sim1/a_N$, a dynamical-to-Hamiltonian
connection theorem with the $a_N$ factor, and a multiscale
UV-summability/nonperturbative mass-generation identity (the missing
dilation Ward / Callan--Symanzik intermediate term of [M,
Proposition~10.9]). The mass gap is not proved.

\end{document}